\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,tikz,array}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\ci}{\chi_{\mathrm i}}
\newcommand{\li}{\operatorname{ch}_{\mathrm i}}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ddoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\ok}{\mathcal L}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rim}{\mathcal R}
\newcommand{\T}{\mathcal T}
\newcommand{\I}{\mathcal I}
\newcommand{\pair}[1]{\mathtt{#1}}
\newcommand{\code}[1]{\texttt{#1}}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \pdftrailerid{} \fi
\hypersetup{pdfauthor={Obinna Okechukwu},
pdftitle={Halin graphs of maximum degree four are incidence 5-colorable},
pdfsubject={Graph coloring},
pdfkeywords={Incidence coloring, list coloring, Halin graph, Klee graph}}
\title{Halin graphs of maximum degree four\\are incidence 5-colorable}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
In an incidence coloring of a graph, each edge receives two colors, one for
each direction. At every vertex the outgoing colors are distinct and differ
from all incoming colors. Every graph with at least one edge needs at least
$\Delta+1$ colors, where $\Delta$ is its maximum degree. In 2002 Wang, Chen
and Pang proved that Halin graphs with $\Delta\ge5$ need exactly $\Delta+1$
colors and asked when equality holds at smaller degrees. Shiu and Sun settled
the cubic case. We prove that every Halin graph of maximum degree four has
incidence chromatic number five. This completes the classification. We also
give a linear-time algorithm for an optimal coloring. The proof analyzes
colorings of the three edges separating a branch from the rest of the graph.

For the list version, Benmedjdoub, Bouchemakh and Sopena gave upper bounds
of six and seven at maximum degrees three and five, respectively. We prove
that the exact values are five and six. The cubic argument uses the
Combinatorial Nullstellensatz and shows that every Klee graph is incidence
5-choosable. At maximum degree four we prove incidence 5-choosability when
at most two vertices have degree four or a pruning condition holds.
Whether every Halin graph of maximum degree four is incidence 5-choosable
remains open.
\end{abstract}



\section{Introduction}
At a vertex of degree four, five colors leave no choice for the incoming
arcs once the outgoing arcs have been colored. All four must use the one
remaining color. Can these local requirements be met simultaneously around
a Halin graph, even when vertices of degree four are adjacent?
For Halin graphs of maximum degree four this question was open.
The best previous upper bound was six, due to Qu as reported
in~\cite[p.~399]{WCP} and also proved by Meng, Guo and
Su~\cite[Corollary 3.7]{MGS}.

A \emph{Halin graph} is obtained from a plane tree $T$ with at least three
leaves and no vertex of degree two by joining its leaves in cyclic order.
We call the added cycle the \emph{rim}. All graphs here are finite and simple.
We write the incidence of $v$ with $vw$ as the arc $v\to w$.
In an incidence coloring~\cite{BM} arcs conflict if they share a tail
or if the head of one is the tail of the other.
Write $\ci(G)$ for the least number of colors and $\li(G)$ for the least
$q$ for which every assignment of a list of $q$ colors to each arc permits
a coloring. At a vertex of maximum degree $\Delta$ the outgoing arcs and
any one incoming arc require distinct colors. Thus
$\Delta+1\le\ci(G)\le\li(G)$.

\begin{theorem}\label{ordinary}
For every Halin graph $G$,
\[
 \ci(G)=
 \begin{cases}
 4 & \text{if }G=K_4,\\
 \max\{5,\Delta+1\}&\text{otherwise}.
 \end{cases}
\]
An optimal incidence coloring can be constructed in linear time.
\end{theorem}
\clearpage

Wang, Chen and Pang~\cite[Theorem 2.1 and p.~399]{WCP} proved the formula
for $\Delta\ge5$. They reported bounds of five and six due to Qu for
$\Delta=3$ and $4$, respectively, and asked when the lower bound
$\Delta+1$ is attained. Shiu and Sun~\cite[Theorem 5.4]{SS} proved that
every cubic Halin graph other than $K_4$ needs five colors.
The new case in Theorem~\ref{ordinary} is $\Delta=4$. There the equality
holds without any restriction on the number or arrangement of the
vertices of maximum degree. A nine-vertex example in
Section~\ref{sharp} shows why the hypothesis on the rim matters.

\begin{theorem}\label{lists}
For a Halin graph $G$ the incidence choice number satisfies
\[
 \li(G)=5\quad(\Delta=3),\qquad
 5\le\li(G)\le6\quad(\Delta=4),\qquad
 \li(G)=\Delta+1\quad(\Delta\ge5).
\]
When $\Delta=4$, five suffice if there are at most two vertices of degree
four or if the pruning condition of Theorem~\ref{pruning} holds.
\end{theorem}

Benmedjdoub, Bouchemakh and Sopena~\cite[Theorem 14 and \S7, Problem 2]{BBS}
determined $\li$ for $\Delta\ge6$ and asked for the best upper bounds
at degrees three, four and five. They obtained six at degrees three and
four except for the wheel on a four-cycle, and seven for that wheel and at
degree five. Theorem~\ref{lists} answers their question at three and five.
The remaining issue at four is whether five always suffice.
For papers also listed with an arXiv version, theorem numbers refer to
that version.

There are two ways to use the same three-edge cut. Kloks and
Wang~\cite[\S2.1]{KW} used such cuts and the edges around them to compute
the strong chromatic index of a cubic Halin graph. Incidence coloring
corresponds to strong edge coloring of the graph obtained by subdividing
every edge once~\cite{BM,KP}. Here it suffices to store the colors on
the cut itself. More importantly, only a few prescribed colorings of
each cut need to extend. Section~\ref{palette} verifies this directly.
Section~\ref{six} finishes the ordinary theorem and the cases of at
least six list colors by coloring the tree first.

With five-element lists a permutation of the colors can destroy
admissibility. Instead we keep the six arc variables on the cut and ask
whether the polynomial of a single vertex belongs to an ideal generated
by the branch. Section~\ref{cubic} uses this test to prove incidence
five-choosability for all Klee graphs. Sections~\ref{wheel} and~\ref{many} treat degree
four. Only the last of these sections needs the larger finite identities
in Appendix~\ref{certificates}.

\section{Five colors across three edges}\label{palette}
Set aside a leaf $z$ of $T$ and root $T-z$ at its neighbor, regarding
$z$ as the parent of the root. Assume $\Delta\le4$.
A branch $B$ consists of a vertex and its descendants. Its type is
the number of children of that vertex, either zero, two or three.
Since the leaves of $B$ form an interval on the rim, exactly three edges leave $B$.
Orient the stem towards the parent and orient the two rim edges in the
direction of traversal from left to right, as in Figure~\ref{branch}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.94, every node/.style={font=\small}]
 \coordinate(v) at (0,1.95);
 \draw[->] (v)--node[right]{$s$}(0,2.83);
 \foreach \x/\k in {-3/1,0/2,3/3}{
  \draw[->,shorten >=3pt] (\x,1.02)--(v);
  \draw (\x,1.02)--(\x-1,0)--(\x+1,0)--cycle;
  \node at (\x,.36){$B_{\k}$};
 }
 \node at (-1.55,1.72) {$t_1$};
 \node at (.25,1.42) {$t_2$};
 \node at (1.55,1.72) {$t_3$};
 \fill (v) circle(1.6pt);
 \foreach \x/\y/\a in {-5.1/-4/\ell,-2/-1/u,1/2/v,4/5.1/r}
  \draw[->] (\x,0)--node[below]{$\a$}(\y,0);
\end{tikzpicture}
\caption{Both colors of each shared rim edge are recorded in a single
state. The path $\ell,u,v,r$ joins the child colorings.}\label{branch}
\end{figure}

Write $E$ for the twenty ordered pairs of distinct colors in
$\{0,1,2,3,4\}$. State $ab$ gives color $a$ to the forward arc and $b$
to its reverse. Write $\overline{ab}=ba$. For states read outwards from
a vertex let $\ok(e_1,\ldots,e_k)$ mean that the first entries are
distinct and none occurs as a second entry.
For a fixed stem state $s$, let $\rim_B(s)\subseteq E^2$ consist of the
left and right states $(\ell,r)$ that extend to a coloring of the branch.
We assign both arcs of every cut edge and check the local rule only
inside the branch. A single leaf therefore gives the relation
\[
 M_0(s)=\{(\ell,r):\ok(s,\bar\ell,r)\}.
\]
For relations $A,B$ write $AB=\{(p,r):\exists q,\ (p,q)\in A,\ (q,r)\in B\}$.
For $d=2,3$ put
\[
 \Phi_s(A_1,\ldots,A_d)=
 \bigcup_{\substack{t_1,\ldots,t_d\in E\\
             \ok(s,\bar t_1,\ldots,\bar t_d)}}
             A_1(t_1)\cdots A_d(t_d).
\]

\begin{lemma}[Boundary induction]\label{induction}
For a branch with ordered children $B_1,\ldots,B_d$,
$\rim_B(s)=\Phi_s(\rim_{B_1},\ldots,\rim_{B_d})$.
Suppose that two families $M_2,M_3$ satisfy, for every $s$ and $d=2,3$,
\begin{equation}\label{inclusion}
 M_d(s)\subseteq
 \bigcap_{(i_1,\ldots,i_d)\in\{0,2,3\}^d}
              \Phi_s(M_{i_1},\ldots,M_{i_d}).
\end{equation}
Then every branch whose root has $d$ children realizes every pair in
$M_d(s)$.
\end{lemma}

\begin{proof}
Restriction to the children gives their stem states and a path of rim
states through their relations. Conversely, consecutive relations in a
path agree on both arcs of the shared edge. Gluing their colorings
leaves only the rule at the parent to check, exactly the condition on
the stems in the union. This proves the equality.

Now fix the actual child types and the requested pair. By
\eqref{inclusion} there exist stems and a path for \emph{these} types
and \emph{this} pair. Induction on height realizes each step in the
corresponding child, starting with $M_0$. Gluing proves the assertion.
\end{proof}

\subsection{Five patterns}
Normalize $s$ to $01$. Write $abcd$ for the pair $(ab,cd)$.
Define $M_2(01),M_3(01)$ by the following representatives, allowing
every permutation of $2,3,4$ and reversal $abcd\mapsto dcba$.
\begin{equation}\label{patterns}
\begin{array}{c@{\qquad}ccccc}
 M_2&\pair{0213}&\pair{2003}&\pair{2113}&\pair{2132}&\pair{2324}\\
 M_3&\pair{0232}&\pair{2023}&\pair{2324}&\pair{2334}&\pair{2342}
\end{array}
\end{equation}
For any $t\in E$ send $0,1$ to the two entries of $t$ and the other colors
to the unused colors in increasing order. This carries $M_i(01)$ to
$M_i(t)$ independently of the order chosen for the unused colors.

\begin{lemma}\label{patternslemma}
The relations in \eqref{patterns} satisfy \eqref{inclusion}.
\end{lemma}
\begin{proof}
For a child word $i_1\cdots i_d$, count the legal tuples of stems
that realize each of the five representatives, counting a tuple only
once even if several paths work. Table~\ref{counts} gives the five
counts as a word in the order of \eqref{patterns}. For example, for
$203$ the last entry is one. The stems $14,12,13$ allow the path
$23,03,40,42$.

\begin{table}[ht]
\centering
\caption{Numbers of successful stem tuples. Each column heading specifies
a child word. The symbol $\mathrm A$ means ten.}\label{counts}
\begin{tabular}{c@{\qquad}cccc}
\toprule
suffix $jk$ & word $jk$ & word $0jk$ & word $2jk$ & word $3jk$\\
\midrule
00 & \texttt{2A123} & \texttt{22323} & \texttt{22212} & \texttt{22111}\\
02 & \texttt{16335} & \texttt{23212} & \texttt{33231} & \texttt{23221}\\
03 & \texttt{46224} & \texttt{12111} & \texttt{21121} & \texttt{11111}\\
20 & \texttt{66342} & \texttt{14313} & \texttt{42133} & \texttt{32112}\\
22 & \texttt{68744} & \texttt{12333} & \texttt{33322} & \texttt{23221}\\
23 & \texttt{64522} & \texttt{12212} & \texttt{21121} & \texttt{11111}\\
30 & \texttt{26271} & \texttt{14323} & \texttt{42232} & \texttt{12111}\\
32 & \texttt{74524} & \texttt{22232} & \texttt{43332} & \texttt{22221}\\
33 & \texttt{78311} & \texttt{12111} & \texttt{21121} & \texttt{11111}\\
\bottomrule
\end{tabular}
\end{table}

Here is the whole calculation. There are $24$ legal stem tuples for
$d=2$ and six for $d=3$. In the latter case every incoming color must
be $1$, and the three outgoing colors towards the children permute
$2,3,4$. For $d=2$ choose two of these in order. Each child can send
either $1$ or the unused color. For each word and each representative
$(\ell,r)$ use the following recurrence.
\[
\begin{array}{l}
 n\gets 0\\
 \text{for each legal }(t_1,\ldots,t_d)\\
 \quad S\gets\{\ell\}\\
 \quad\text{for }a=1,\ldots,d\quad
    S\gets\{y:(x,y)\in M_{i_a}(t_a)\ \text{for some }x\in S\}\\
 \quad n\gets n+[r\in S]
\end{array}
\]
Brackets denote indicators. Every count is positive. Reversing the
order of the children reverses the path and swaps the entries of each
rim state. All reversed words occur in the table. This accounts for
reflection, and color symmetry gives all stems.
\end{proof}

To restore $z$ with root stem $01$ we need $(r,\ell)\in M_0(10)$. For a root with two
children take $\pair{2003}$, and for three take $\pair{2334}$.
The leaf rule checks both choices. Lemmas~\ref{induction}
and~\ref{patternslemma} now give a five-coloring. To find such patterns, start with $M_2=M_3=E^2$.
Discard a pair as soon as one child word has no path for it.
With simultaneous updates by the right side of \eqref{inclusion}
the two sizes decrease from $(400,400)$ through
$(289,129)$ and $(156,87)$ to $(120,78)$ and then stay fixed.
One may then discard entire symmetry classes as long as
\eqref{inclusion} and the two root choices persist. Each relation
in \eqref{patterns} has just $48$ pairs. Table~\ref{counts}
verifies the smaller relations directly.

\subsection{The cubic lower bound}
Label the vertices of $K_4$ distinctly and color each arc by the
label of its head. To recover the obstruction of Shiu and
Sun~\cite[Theorem 5.4]{SS}, suppose that a cubic graph has an incidence
four-coloring. Each vertex receives just one color. These colors label
the vertices so that every closed neighborhood has four distinct labels.
In particular vertices at distance at most two have distinct labels.

In the rooted tree of a cubic Halin graph other than $K_4$ take a
deepest internal vertex $v$. It has a sibling and two leaf children.
Together with its children it forms a triangle. The neighbors across
the three edges leaving a triangle must all have the fourth label.
If the sibling is a leaf, it is adjacent on the rim to one of the
children. It and the parent of $v$ must therefore have the same label,
although they are adjacent. Otherwise the sibling also has two leaf
children. The siblings, their parent and the two consecutive leaves
between the two branches form a five-cycle. Its five vertices are
pairwise within distance two. This too is impossible.

\section{Coloring the tree first}\label{six}
When all lists have size at least $\Delta+1$ we can color the tree
greedily~\cite[Corollary 7]{BBS}. At a root choose distinct colors for
the outgoing arcs. At each child color the arc back to its parent
avoiding all outgoing colors of the parent. Now the two colors on the
parent edge are fixed. The other outgoing arcs at the child can avoid
both and be distinct. Repeat down the tree.

A rim arc $x\to y$ must now avoid the colors of three tree arcs,
$x\to p(x)$, $p(x)\to x$ and $y\to p(y)$, where $p$ gives the
tree neighbor of a leaf. Around the rim record the two arcs of each
edge, forward first. Conflicts among rim arcs occur exactly at cyclic
distance one or two. Thus the remaining graph to color is $C_N^2$,
where $N$ is twice the rim length~\cite[Theorem 5]{BBS}. The uniform
list result of Prowse and Woodall~\cite{PW} gives four as a sufficient
list size. With six initial colors only three may remain. We will need
to save a fourth color at just two well-placed positions.

\subsection{Two larger lists on a cycle}
We recall the coefficient form of the Combinatorial Nullstellensatz
\cite[Theorem 1.2]{Alon}. Give the colors distinct real values. Suppose
a polynomial $P$ has a nonzero coefficient at $x^a$ with
$\sum a_i=\deg P$ and $a_i<|L_i|$. Then $P$ is nonzero somewhere on
$\prod L_i$. Indeed, reduce successively modulo
$\prod_{c\in L_i}(x_i-c)$ in each variable. Every replacement lowers
total degree, so the indicated coefficient survives. A polynomial of
degree less than $|L_i|$ in each variable that vanishes on the grid
is zero by successive univariate interpolation. We will use this
argument for products of differences, as in the graph polynomial
method of Alon and Tarsi~\cite{AT}.

\begin{lemma}\label{cycle}
Let $N\ge6$ be even. Lists of size at least three suffice for $C_N^2$
if two positions at cyclic distance at least three have lists of size
at least four. One larger list suffices when $N\equiv1\pmod3$, and
none is needed when $3\mid N$.
\end{lemma}
\begin{proof}
Consider $P=\prod_{i\bmod N}(x_i-x_{i+1})(x_i-x_{i+2})$.
A choice of the second term of a factor sends one unit of exponent
forward by one or two positions, with a minus sign. At a position
let $a,b$ be the bits arriving by the two lengths and let $c$ be
the bit already in transit to the next position. Sending bits $d,e$
forward leaves exponent $a+b+2-d-e$ and state $(d,c,e)$.
Consequently $[x^j]P=\tr(X_{j_0}\cdots X_{j_{N-1}})$, where the
only nonzero entries of the eight by eight matrices are
\[
 (X_{a+b+2-d-e})_{(a,b,c),(d,c,e)}=(-1)^{d+e}
 \qquad (a,b,c,d,e\in\{0,1\}).
\]
Every choice determines its starting state uniquely across the cut.

Write $B=X_2$ and $Y(h)=X_3BX_1B^{h-3}$ for $h\ge3$.
The word $Y(h)$ spends the extra unit at its first position and
recovers it two positions later. Direct multiplication gives
\[
\begin{gathered}
 B^4=B,\qquad \tr B^6=6,\qquad \tr Y(7)=2,\\
 \bigl(\tr(Y(d)Y(14-d))\bigr)_{d=4,5,6}=(2,1,1),\\
 \bigl(\tr(Y(d)Y(8-d))\bigr)_{d=3,4,5}=(1,2,1).
\end{gathered}
\]
Positive powers of $B$ depend only on the exponent modulo three.
For $N\equiv0,1$ use $B^N,Y(N)$ respectively. For $N\equiv2$
use $Y(d)Y(N-d)$ for the two gaps. If a gap is three, the other
reduces to five. Otherwise the unordered residues of the gaps are
represented by $(4,10)$ or $(5,9)$ with both final powers positive.
All the required traces are nonzero, and only the larger lists have
exponent three.
\end{proof}

\subsection{Saving a color at an end of the tree}
We use the elementary representatives criterion of Hall~\cite{Hall}.
Distinct representatives exist if every $k$ sets have union of size
at least $k$. Indeed, if a nonempty proper subfamily attains equality,
solve it first and delete its union from the remaining sets, which
still satisfy the criterion. Otherwise choose any representative for
one set and delete it from the others. Induction, starting with one
set, proves the claim.

Assume $\Delta\le5$ and trim all lists to six. Suppose the internal
vertices of $T$ induce a tree with at least two vertices. At an end
$t$ of that tree choose consecutive leaf neighbors $x,y$ in rim order.
They exist since $t$ has only one internal neighbor.

\begin{lemma}\label{saving}
One can forbid at most one color on the arc entering $t$ from its
internal neighbor so that every legal coloring of that edge respecting
the restriction extends over the leaf edges at $t$ with at least four
colors left for $x\to y$.
\end{lemma}
\begin{proof}
Let $a,b$ be the colors entering and leaving $t$ on the internal edge.
Delete $a,b$ from the remaining outgoing lists at $t$. There are at
most four sets, each of size at least four. Distinct representatives
can avoid any further prescribed color unless there are four identical
sets $D$ of size four. Indeed, after the further deletion only the
union of all four sets can violate Hall's condition.

Write $P,R,A$ for the lists of $x\to t,y\to t,x\to y$. It suffices
to give the first two arcs equal colors or to give one of them a
color outside $A$. Outside the exceptional case we can reserve a
color other than $b$ for one of these purposes. Otherwise
$P\setminus\{b\}$ and $R\setminus\{b\}$ would be disjoint subsets
of $A$ of size at least five each. Avoid the reserved color when
choosing the outgoing representatives at $t$. Each unassigned arc
entering $t$ can avoid all its outgoing colors.

In the exceptional case the outgoing colors are $S=D\cup\{b\}$,
and the four original lists towards leaves all equal
$U=S\cup\{a\}$. Failure would force $P\setminus S$ and
$R\setminus S$ to be disjoint nonempty subsets of $A$. Also
$D\subseteq A$, since $t\to x$ can receive any color of $D$.
These three disjoint sets fill $A$, so the first two are singletons.
Both $P$ and $R$ therefore contain $S$ and $P\cap R=S$.
Hence the bad color $a$, if one exists, is the unique element of
$U\setminus(P\cap R)$. This description uses only the original
lists and makes the restriction independent of $b$.
\end{proof}

\begin{proposition}\label{large}
Every Halin graph satisfies $\li(G)\le\max\{6,\Delta+1\}$.
\end{proposition}
\begin{proof}
For $\Delta\ge6$ the greedy tree coloring leaves at least four
colors everywhere on the rim, as in~\cite{BBS}. Apply
Lemma~\ref{cycle}. Otherwise select two ends as above whenever
possible. Their chosen rim edges are vertex-disjoint, so the two
designated positions are at cyclic distance at least three.

Root the internal tree away from the selected ends if it has more
than two vertices. Color as in the greedy procedure, giving priority
at each vertex to the at most two outgoing arcs restricted by
Lemma~\ref{saving}. Each has at least three choices even after the
two fixed colors and one forbidden color are removed. At the selected
ends use the extensions in that lemma. If there is only one internal
edge, first choose distinct colors on it respecting both restrictions.
Now Lemma~\ref{cycle} applies.

For a star with three leaves no saving is needed. For four leaves
designate two disjoint rim edges, and for five leaves designate one,
since $10\equiv1\pmod3$. For each designated arc use $P,R,A$ as
above. Prescribe a common color in $P\cap R$ on both inward spokes
if possible. Otherwise prescribe a color outside $A$ from $P\cup R$
on the corresponding inward spoke. The hub can choose distinct
outgoing colors avoiding the at most two prescribed colors for four
leaves or one for five. Complete the inward spokes and apply
Lemma~\ref{cycle}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{ordinary}]
The five-color construction, the cubic lower bound and
Proposition~\ref{large} give the formula. For the algorithm assume
adjacency lists and constant-time operations on vertex and color
indices. If the tree and rim are not supplied, Eppstein's
algorithm~\cite[Theorem 7]{Epp} recovers them in linear time.
A traversal of the rim orders the leaves. A traversal of the rooted
tree gives the first leaf index of each branch, so for $\Delta\le4$
the children can be ordered in constant time per vertex.
Store one witness in \eqref{inclusion} for each pair and word and
pass the requests down the tree, using the direct labeling on $K_4$.

At degree five the choices in Proposition~\ref{large} have bounded size.
For $\Delta\ge6$ label the tree vertices from $1,\ldots,\Delta+1$.
At each vertex label the children successively from the beginning of
this range, skipping the labels of the vertex and its parent. This
takes time proportional to one plus the number of children. Color
tree arcs by the label of the head. For each rim arc keep four
available colors among the first seven. In both regimes the rim
has bounded list sizes. Try all choices for its first two positions,
record each attainable pair of latest colors and a predecessor,
check the wraparound conflicts and trace back. This takes linear
time and space in the number of vertices.
\end{proof}

\section{Two consequences for ordinary colors}\label{sharp}
A single common edge state is easy to match. This observation extends
Theorem~\ref{ordinary} beyond plane graphs. Given disjoint graphs, a
\emph{splice} deletes an edge $ab$ of the first and an edge $cd$ of the
second and adds $ac,bd$.

\begin{corollary}\label{splice}
A graph obtained by repeated splices of Halin graphs has incidence
chromatic number $\Delta+1$ if its maximum degree is at least four.
\end{corollary}
\begin{proof}
In any two incidence $k$-colorings permute the second palette so
that $cd$ has the state of $ba$. Retain at each endpoint the outgoing
color of its deleted edge on its new edge. Its incoming color is then
unchanged as well. This works for arbitrary graphs. Splicing preserves
all degrees, so each initial graph can use the final $\Delta+1$ colors
by Theorem~\ref{ordinary}.
\end{proof}

A different extension allows a vertex on the outer face to have
degree four. A \emph{pseudo-Halin graph} is a 2-connected plane graph
of minimum degree at least three in which deleting the boundary edges
of one face leaves a tree~\cite[Definition 1.1]{MGS}. Meng, Guo and
Su~\cite[Theorem 3.6 and Corollary 3.7]{MGS} give an upper bound of
six at maximum degree four. The next example attains it.

\begin{proposition}\label{pseudo}
The pseudo-Halin graph in Figure~\ref{nine} has $\ci=6$.
\end{proposition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.86,every node/.style={font=\small}]
 \coordinate (A) at (-1.05,1.48);
 \coordinate (B) at (0,-1.62);
 \coordinate (C) at (1.05,1.48);
 \coordinate (v) at (-2.73,.86);
 \coordinate (w) at (-2.73,-.97);
 \coordinate (t) at (2.73,.86);
 \coordinate (z) at (2.73,-.97);
 \coordinate (u) at (-1.78,.02);
 \coordinate (s) at (1.78,.02);
 \draw[thick] (w)--(v)--(A)--(C)--(t)--(z)--(B)--cycle;
 \draw (w)--(u)--(v) (u)--(A)--(B)--(C)--(s)--(t) (z)--(s);
 \foreach \i/\pos/\txt in {A/above/A,C/above/C,B/below/B,v/left/v,w/left/w,t/right/v',z/right/w',u/below/u,s/below/u'}
   \fill (\i) circle (1.8pt) node[\pos]{$\txt$};
\end{tikzpicture}
\caption{Deleting the outer seven-cycle leaves a tree. The central
triangle forces incompatible colors on the triangle at the left.}\label{nine}
\end{figure}

\begin{proof}
The outer cycle together with the two interior vertices, each joined to
three cycle vertices, is 2-connected. The remaining edges after cycle
deletion form the tree shown. In five colors let $a,b,c$ be the unique
incoming colors at $A,B,C$. The triangle makes these distinct. Write
$r,s$ for the other colors. Then $A\to u,A\to v$ use $r,s$, and
$B\to w$ has some color $z\in\{r,s\}$. At $w$ the two arcs towards
$u,v$ avoid $b,z$ and also $a$, since $u,v$ send $a$ to $A$. They
therefore use $c$ and the other member of $\{r,s\}$. Now $u\to w$
and $v\to w$ must avoid $a$ and all three outgoing colors at $w$.
Both are forced to $z$, although one of $u,v$ receives $z$ from $A$.

For completeness, a six-coloring is given below. Each column lists
the two colors in forward and reverse order for the edge above it.
\[
\begin{array}{ccc@{\quad}ccc@{\quad}ccc@{\quad}ccc@{\quad}ccc}
 AB&BC&CA&Au&Av&Bw&uv&vw&wu&Cu'&Cv'&Bw'&u'v'&v'w'&w'u'\\
 45&14&23&02&12&32&10&31&03&01&51&02&24&05&43
\end{array}
\qquad\qedhere
\]
\end{proof}

\section{Substitution at a cubic vertex}\label{cubic}
The color permutation in Corollary~\ref{splice} explains the difficulty
with lists. Even when two pieces admit colorings, the permutation
needed to join them may take a color outside its list. We keep the
variables on the cut unassigned. We will only have to recover one
polynomial, the polynomial of the vertex being replaced.

\subsection{The boundary ideal}
At a vertex of degree $d$ let $x_i$ be the variable of the outgoing arc
on edge $i$, and $y_i$ that of its reverse. Use the vertex factor
\[
 F_d=\prod_{i<j}(x_i-x_j)\prod_{i\ne j}(x_i-y_j).
\]
Multiply these factors over all vertices and include one factor $x-y$
per edge for its two opposite arcs, with either choice of direction.
The variables at opposite ends of an edge are identified in reverse
order. Each forbidden equality now occurs exactly once. Denote the
product by $P_G$.

For any set $U$ of arc variables write
$R(U)=\F[U]/(x^5:x\in U)$. Say that $G$ \emph{survives} if $P_G$
is nonzero in this ring for the full set of arcs. Equivalently,
the integer polynomial has an odd coefficient with every exponent
at most four. Homogeneity and the grid argument of Section~\ref{six}
then give $\li(G)\le5$. The interpolation takes place over the reals.
Reduction modulo two serves only to detect a nonzero integer.
Truncation during multiplication is valid because exponents can only
increase, as in~\cite[Observation 12]{Dvorak}.

Cut three edges around a piece $D$ and call the three exposed ends
\emph{ports}. Keep both variables at each port, outgoing first.
The product for $D$ includes the vertex factors in $D$ and the
internal edge factors. Omit the three cut-edge factors. Write this
product in the truncated ring as
\[
                 \sum_\alpha z^\alpha B_\alpha(x,y),
\]
where $z$ comprises the internal arcs. The $B_\alpha$ are polynomials
in the six port variables. Their coefficient arrays will also be
called boundary tensors.

\begin{lemma}[Boundary ideal]\label{ideal}
Suppose $F_3$ belongs to the ideal generated by the $B_\alpha$ in the
ring on the port variables. Replacing a cubic vertex by $D$, with
the corresponding ports matched, preserves survival.
\end{lemma}
\begin{proof}
Let $Q$ be the product of the exterior factors and the three cut-edge
factors. Before replacement the product is $QF_3$. If the new product
vanishes, extracting each $z^\alpha$ gives $QB_\alpha=0$ since $Q$
uses no internal variable. Multiplication by $Q$ then kills the whole
ideal, including $F_3$.
\end{proof}

Usually a binary sum of the $B_\alpha$ will give $F_3$. The freedom
to multiply by a monomial before summing will matter in
Section~\ref{many}. The direction of the lemma is important. We first
prove survival for a smaller graph and then enlarge it. Mere
choosability of the smaller graph would give no such implication.

\subsection{Two levels of triangles}
A \emph{triangle expansion} replaces a cubic vertex by a triangle,
attaching its three old edges to distinct corners. A \emph{Klee graph}
is obtained from $K_4$ by such expansions~\cite{Klee}. Every cubic
Halin graph is a Klee graph. Indeed, contract a deepest internal
vertex and its two leaf children to a leaf, stopping at the star with
three leaves and its rim. Each inverse move replaces a vertex
by a triangle.

Write $F=F_3$. It has degree nine. An open triangle has degree
$3\cdot9+3=30$, so an extraction of internal degree $21$ leaves
exactly degree nine on the ports. There are $56$ such extractions,
since their six exponents have total deficit three from all fours.
An extraction at a second triangle gives another independent choice
of six exponents. We group two levels of expansions together.

\begin{lemma}\label{triangles}
Expand a cubic vertex and then expand $d$ of its new corners once
each, where $1\le d\le3$. For the resulting piece $D_d$, the binary
span of the boundary tensors contains $F$.
\end{lemma}

\begin{proof}
We give the finite calculation. On one port of $F$ the exponent pair
$(a,b)$ has $0\le a\le4$, $0\le b\le2$. Thus $F$ is an array of
shape $15\times15\times15$. Joining two ports in the given order and
extracting exponents $p,q$ on the two arcs amounts to inserting the
matrix
\begin{equation}\label{edge}
 E_{pq}[(a,b),(c,d)]=
 [(p,q)=(a+d+1,b+c)]-[(p,q)=(a+d,b+c+1)] .
\end{equation}
Indeed the local product is $x^{a+d}y^{b+c}(x-y)$. We retain the
signs for later integer calculations.

For the three directed edges in cyclic order let $t=(u,v,w)$ list
their exponent pairs. If $A_i$ is the slice at external state $i$,
with its other two ports ordered previous, next, put
\[
 \T_t(A,B,C)_{ijk}=\tr(A_iE_u B_jE_v C_kE_w).
\]
Expanding the trace sums once over all joined states. Enumerate
the six-tuples of sum $21$ with entries in $\{0,\ldots,4\}$ in
decreasing lexicographic order as $t_0,\ldots,t_{55}$, reading
successive digits in pairs. Put
$C_{-1}=F$ and $C_j=\T_{t_j}(F,F,F)$ for $0\le j<56$.

For example, expanding just the first corner gives the column
$\T_{t_r}(C_i,F,F)$ for each pair $i,r$. The goal is to express $F$
as a sum of these columns. The following small sets of columns suffice. For $s=1,\ldots,N$
take the first $d+1$ base-$56$ digits of $s^7\bmod 2147483647$,
least significant first, padding with zeros. Take the first $d$
digits as the expanded corner indices in order. Complete the triple
$i,j,k$ with $-1$ and use the last digit as $r$.
The column is $\T_{t_r}(C_i,C_j,C_k)$ flattened in port order.
The digit rule merely specifies a reproducible selection.
\[
 \begin{array}{c@{\qquad}r@{\qquad}r@{\qquad}r@{\qquad}r}
 \toprule
 d&N&\text{binary rank}&\text{rank with }F&\text{terms in a sum for }F\\
 \midrule
 1&501&455&455&223\\
 2&457&455&455&219\\
 3&456&456&456&237\\
 \bottomrule
 \end{array}
\]
For reproduction, at the first nonzero coordinate of each column add
the stored column with that pivot, repeating until zero or a new pivot
is found. In the latter case store the reduced column. In each row
the final column $F$ reduces to zero. Alternatively, summing the
quadruples $(i,j,k,r)$ listed in \code{substitutions.json} gives $F$
in all $3375$ coordinates. All placements follow by port symmetry
over $\F$.
\end{proof}

\begin{theorem}\label{klee}
Every Klee graph survives and hence is incidence five-choosable.
\end{theorem}
\begin{proof}
Record the expansions at each original vertex in a rooted ternary
tree. If an expanded node has an expanded child, take a deepest such
node. Each of its expanded children has only unexpanded children.
The piece is exactly one of the $D_d$, so Lemmas~\ref{ideal}
and~\ref{triangles} reduce the proof by induction to a graph with
fewer expansions.

There remain four original vertices, each expanded at most once.
If two or more were expanded, set one expanded triangle aside.
The other three original vertices with their expansions form a
$D_d$ across the three edges to that triangle. Contracting that
piece gives $K_4$. Thus it suffices to start the induction on $K_4$
and the triangular prism.

Glue a triangle to a single vertex or to a second triangle in matching
port order. Direct multiplication by \eqref{edge} gives the following
integer coefficients up to sign. The first two columns of pairs
follow the cyclic orders and the joining edges point from the first
piece to the second.
\[
 \begin{array}{lcccc}
 \toprule
 &\text{first triangle}&\text{second piece}&\text{joining edges}
     &\text{absolute value}\\
 \midrule
 K_4&34\ 34\ 44&\text{vertex}&44\ 14\ 34&1\\
 \text{prism}&33\ 44\ 24&24\ 44\ 34&44\ 34\ 34&65\\
 \bottomrule
 \end{array}
\]
Both are odd.
\end{proof}

Kang and Park~\cite[Theorem 1.3]{KP} proved an upper bound of six
for every loopless subcubic multigraph. For cubic Halin graphs Theorem~\ref{klee}
and the ordinary lower bound leave only one sharpness question.

\begin{proposition}\label{k4}
The incidence choice number of $K_4$ is five.
\end{proposition}
\begin{proof}
Label the perfect matchings $A,B,C$. On both arcs of each edge
delete its matching label from $\{0,1,A,B,C\}$. Each color has at
most three occurrences, since tails are distinct and no head can be
a tail of the same color. Three occurrences must have a common head.
This is impossible for a matching label, excluded on one edge at
each vertex. As $12=3+3+2+2+2$, all capacities must be attained.

Let $u,v$ be the heads of the two triples. They are distinct since
each triple fills a head. At the other vertices $p,q$ the arcs
$p\to q,q\to p$ cannot use the triple colors, already used towards
$u,v$. Rename their colors $A,B$, respectively. Then $pq,uv$ have
label $C$. One of $u,v$, say $u$, has $up$ labeled $B$ and $uq$
labeled $A$. Neither $u\to p$ nor $u\to q$ can use a triple color,
since one enters $u$ and the other is used on $u\to v$.
The former arc also avoids $A$ because of $p\to q$, the latter
avoids $B$ because of $q\to p$. Both are forced to $C$.
\end{proof}

\section{One vertex of degree four}\label{wheel}
Call a vertex of degree four a \emph{hub} when $\Delta=4$. Rooting the
tree at its only hub exhibits a graph with one hub as the wheel $W_4$
on a four-cycle with a sequence of triangle expansions at cubic
vertices. Each time a leaf acquires two leaf children the old leaf
becomes a triangle. We prove the result allowing expansions at
arbitrary cubic vertices of this wheel.

\begin{theorem}\label{one}
The wheel $W_4$ and every graph obtained from it by triangle expansions
at cubic vertices have incidence choice number five.
\end{theorem}

\subsection{Expanded wheels}
By Lemmas~\ref{ideal} and~\ref{triangles} we can reduce the expansion
trees, but we must stop before a reduction would remove the last
expansion. In fact the bare wheel will require a different argument.
As long as there is a node with an expanded child, take a deepest
such node and reduce its $D_d$ unless this would leave the bare wheel.
Thus every nonempty sequence of expansions reduces to one of two forms.
\begin{enumerate}
\item A nonempty subset of the four rim positions has been expanded
once. Number the positions $0,1,2,3$ in cyclic order. Up to rotation
the expanded positions have masks $1,3,5,7,15$, giving position $i$
weight $2^i$.
\item Only position zero has been expanded, and a nonempty subset of
its three new corners has been expanded once more. Such a reduction must act at the root of
the only nontrivial expansion tree.
\end{enumerate}

All twelve possibilities have a common coefficient prescription.
At sector $i$ number the four original arcs $4i,\ldots,4i+3$ in the
order spoke out of the hub, spoke back, rim edge to the next sector,
rim edge back. Give arcs $8,14$ exponent three and all other original
arcs exponent four. At every first expansion use internal pairs
$(24,43,44)$, that is, $t_{52}$, in cyclic order starting at the
corner facing the hub and proceeding to the previous and next rim
ports. At a second expansion use $(44,43,24)=t_6$ starting at its
external port, then previous, then next in the first triangle.

Here are the contractions for checking the prescription. Write $H=F_4$.
For a sector tensor $A$, spoke pair $u$ and rim pair $v$ put
\[
 M_i(h)=\left(\sum_j E_u[h,j]A_j\right)E_v.
\]
The index $h$ runs over hub port states. As in \eqref{edge},
multiplying along the rim and summing over the four hub states gives
\begin{equation}\label{wheeltrace}
 \sum_{h_0,\ldots,h_3} H[h_0,h_1,h_2,h_3]\,
 \tr\bigl(M_0(h_0)M_1(h_1)M_2(h_2)M_3(h_3)\bigr).
\end{equation}
For this calculation the hub states have $0\le a\le4$, $0\le b\le3$.
In the first form use $C_{52}$ at a marked position and $F$ elsewhere.
In the second use $\T_{t_{52}}(A,B,C)$ at position zero, with $C_6$
at each marked corner and $F$ at every unmarked corner, and use $F$
at the other three positions. In the order of the masks the values
of \eqref{wheeltrace} modulo two are
\[
\begin{array}{lcc}
 &\text{masks}&\text{values}\\
 \text{first form}&1,3,5,7,15&1,1,1,1,1\\
 \text{second form}&1,2,3,4,5,6,7&1,1,1,1,1,1,1.
\end{array}
\]
This verifies survival in both forms. Reversing the reductions proves
Theorem~\ref{one} for every nonempty sequence of expansions.

\subsection{The bare wheel}
The degree of $P_{W_4}$ is $18+4\cdot9+8=62$, just two below the
total capacity $16\cdot4$. In the remainder on the lists, the coefficient
of a suitable monomial of degree $61$ can detect whether different
spokes have the same list. We use the following
specialization of Dvo\v r\'ak's criterion~\cite[Theorem 5]{Dvorak}.

\begin{lemma}\label{marked}
Suppose that five-element lists admit no incidence coloring.
For a color $\gamma$ write $b_i=[\gamma\in L_i]$. If $0\le f_i\le4$
and $\sum_i f_i=\deg P_G-1$, then
\[
              \sum_i b_i[x^{f+e_i}]P_G=0,
\]
where $e_i$ is the $i$th unit vector.
\end{lemma}
\begin{proof}
Give each color a separate indeterminate. Over their rational function
field the grid remainder of $P_G$ is zero by interpolation. The
divisors are monic, so all its coefficients are integer polynomials
in the color indeterminates. Specialize the indeterminate for $\gamma$
to one and all others to zero. The reduction rules become
$x_i^5=b_i x_i^4$. A monomial contributing to $x^f$ must lose precisely
one unit of degree. This gives the displayed sum over $f_i=4$.
For $f_i<4$ the coefficient at $f+e_i$ already vanishes, since it
would survive unchanged in top degree.
\end{proof}

Take $f_i=4$ except for $f_5=f_9=f_{14}=3$. Its sum is $61$.
Using \eqref{wheeltrace} over the integers with all sectors equal to
$F$ gives, up to a common sign,
\begin{equation}\label{wheelrow}
 \left([x^{f+e_{4i+j}}]P_{W_4}\right)_{0\le i,j<4}
 =
 \begin{pmatrix}
   7&0&0&0\\ 2&0&0&0\\ -3&0&0&0\\ -6&0&0&0
 \end{pmatrix}.
\end{equation}
For precision, use all hub states $0\le a\le6$, $0\le b\le3$ here.
For each entry split $f+e_{4i+j}$ into successive pairs and use
them alternately for $u,v$ in \eqref{wheeltrace}, allowing a five.
At the hub order the ports $0,1,2,3$, and at a rim vertex use
spoke, previous, next. One can expand the first product in $F_d$
as $\det(x_i^{d-j})_{1\le i,j\le d}$ and multiply by the remaining
factors to reproduce the calculation.

Were the lists bad, Lemma~\ref{marked} would give
\[
                 7b_0+2b_4=3b_8+6b_{12}.
\]
The two sides take values in $\{0,2,7,9\}$ and $\{0,3,6,9\}$,
respectively. Equality forces all four bits to agree. Applying this
to every color shows that the four outward spoke lists coincide.

\begin{lemma}\label{common}
Five-element lists on $W_4$ admit a coloring whenever all four
outward spoke lists are the same set $S$.
\end{lemma}
\begin{proof}
We will leave one color $\alpha$ of $S$ unused on the outward spokes.
An inward spoke may then use $\alpha$ or any color outside $S$.
For a directed rim edge $x\to y$ let $P,R$ be the inward spoke lists
at $x,y$ and let $A$ be its own list. Call $\alpha$ good for this
edge if we can choose the two inward colors equal or one outside $A$.

At least three choices of $\alpha$ are good. Indeed, a common color
outside $S$, or a color of $(P\cup R)\setminus S$ outside $A$, works
for every choice. Otherwise the outside sets are disjoint subsets
of $A$. Write $p=|P\setminus S|$, $q=|R\setminus S|$ and
$w=|S\setminus(P\cup R)|$. A bad $\alpha$ either occurs in neither
list or occurs in exactly one and belongs to $A$. There are $p+q-2w$
elements of $S$ in exactly one list, and just $5-p-q$ places left
in $A$. The number of bad choices is therefore at most
\[
 w+\min\{p+q-2w,5-p-q\}\le \tfrac52 .
\]
It is an integer, hence at most two.

Choose two opposite rim edges and direct them around the rim. Their
good sets intersect. Fix a common $\alpha$ and choose the four inward
colors as above. From each rim list delete the inward colors at the
two endpoints. At least three colors remain everywhere and at least
four on the two designated arcs. Lemma~\ref{cycle} colors the rim.

It remains to assign the four colors of $S\setminus\{\alpha\}$
bijectively to the outward spokes. Each spoke must avoid only the
two outgoing rim colors at its head, so it has at least two choices.
In $C_8^2$ each color occurs at most twice, since consecutive
occurrences must be at least three positions apart. Thus any three
spokes between them allow all four colors. Hall's criterion completes
the assignment.
\end{proof}

By \eqref{wheelrow} every bad assignment would satisfy the hypothesis
of Lemma~\ref{common}, a contradiction. The degree lower bound
finishes the proof of Theorem~\ref{one}.

\section{Pruning the subtree spanned by the hubs}\label{many}
Let $\Delta=4$. For a set $A$ of at least two hubs let $S(A)$ be the
smallest subtree of $T$ containing $A$. Mark every member of $A$ and
every vertex of degree three in $S(A)$. Starting with all hubs, apply
the following rule while $|A|>2$. From a leaf $h$ of $S(A)$ walk to
the next mark. If at least two vertices intervene, remove $h$ from
$A$ and recompute the marked subtree.

\begin{theorem}\label{pruning}
If a sequence of these steps reaches two hubs, then $G$ survives and
$\li(G)=5$. In particular this holds for every graph with exactly two
hubs and for every graph with at least two hubs at pairwise tree
distance at least five.
\end{theorem}

The condition places no bound on the sizes of the cubic branches
hanging from the connecting subtree. Two cubic vertices on the approach to a hub suffice for
a substitution, as Figure~\ref{prune} illustrates.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.85, every node/.style={font=\small}]
 \foreach \x/\a in {0/h,1.8/u,3.6/v,5.4/w,9.6/w}{
    \fill (\x,0)circle(2pt) node[below=2pt]{$\a$};}
 \draw (0,0)--(5.4,0);
 \foreach \x/\y in {-1.25/0,-.95/1.05,-.95/-1.05}{
  \draw (0,0)--(\x,\y); \draw[fill=white] (\x,\y)circle(3pt);}
 \foreach \x in {1.8,3.6}{
  \draw (\x,0)--(\x,1.1); \draw[fill=white](\x,1.1)circle(3pt);}
 \foreach \x in {5.4,9.6}{
   \draw (\x,0)--(\x+.8,.74) (\x,0)--(\x+.8,-.74);}
 \draw[dashed] (4.5,-.78)--(4.5,.84);
 \node at (7.05,0){$\Longrightarrow$};
 \draw (7.94,0)--(9.6,0);
 \fill (7.94,0) circle(2pt) node[below=2pt]{leaf};
\end{tikzpicture}
\caption{The cut beyond $v$ replaces the terminal branch by a leaf.
Open circles represent arbitrary cubic branches. The rim is suppressed.
The vertex $w$ need not be marked.}\label{prune}
\end{figure}

\begin{lemma}\label{branchideal}
Suppose that the first two vertices $u,v$ after a terminal hub $h$
in the subtree spanned by all current hubs are unmarked.
Cut the tree just beyond $v$ towards the remaining hubs and cut the
two rim edges of this branch. The resulting piece can replace a
cubic vertex while preserving survival.
\end{lemma}

\begin{lemma}\label{two}
Every Halin graph with precisely two hubs survives.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{pruning} from the two lemmas]
At each deletion replace the indicated branch by a leaf and restore
the rim in plane order. No path between remaining hubs changes, and
the graph is again Halin. Start with Lemma~\ref{two} and reverse
the replacements by Lemma~\ref{branchideal}.

For the distance assertion take a longest path of $S(A)$, whose ends
must belong to $A$. Start at one end. If the next mark is a hub, at
least four vertices intervene. Otherwise it is a fork. The distance
from the fork to a hub in the third direction is at most the distance
back to the starting hub, by maximality of the path. Their sum is at
least five. Thus the starting hub is at least three edges from the
fork. The rule applies, and the pairwise distances persist. The
degree lower bound gives equality.
\end{proof}

\subsection{The two local reductions}
The open branch in Lemma~\ref{branchideal} consists of a hub with
three side branches, followed by two cubic parents with one side
branch each. These five side branches contain no hub. Each is a leaf
with a sequence of triangle expansions. The reductions of
Lemma~\ref{triangles} shorten it to a leaf or a single triangle.
It suffices to handle this reduced piece, then undo the reductions
using Lemma~\ref{ideal}.

Here is why the ideal in Lemma~\ref{ideal} is useful. A hub together
with its three bare sectors has degree $18+3\cdot9+5=50$ before
extraction on its five internal edges. Taking exponent four on each
of the ten internal arcs leaves degree ten. Each new cubic parent
with a bare side adds $2\cdot9+3=21$ before extraction on three
edges, which can remove $24$. Thus after two steps the least possible
boundary degree is four. The target $F$ has degree nine.
The five units of difference can be distributed between smaller
extractions and multiplication at the boundary. Expanding a sector
and extracting degree $21$ in its triangle preserves this calculation.

\begin{proof}[Proof of Lemma~\ref{branchideal}]
Call the initial hub with its three sectors a fan. If an outside
sector is expanded, the eleven boundary tensors of the bare fan
with total internal deficit at most one are in the span of extractions
on the given fan, by Appendix~\ref{fans}. Thus we need only two
inputs, the bare fan or a fan with its middle sector expanded.
Reflect to put the first side branch on the left. There are two
positions for the second side, and each side is a leaf or a triangle.
For these $2\cdot2\cdot4=16$ choices Appendix~\ref{steps} expresses
$F$ as a sum of extractions multiplied by boundary monomials.
Joining more edges is linear in the fan, so substituting the eleven
identities into this sum is valid. Lemma~\ref{ideal} proves the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{two}]
Let $m$ be the number of intervening vertices on the tree path
between the two hubs. If $m\ge5$, apply the branch construction at
both ends. The pieces are disjoint and at least one cubic vertex
remains between them. Replacing both by leaves gives a cubic Halin
graph, which survives by Theorem~\ref{klee}. Restore the two pieces
by Lemma~\ref{branchideal}. When $m=4$ the two replacements would
leave no internal vertex, so we include that length in the next case.

For $0\le m\le4$ reduce the cubic side branches and compress both
fans as above. Each end has two types. Each intervening vertex has
one side branch of either type, on either side. Reflection fixes the
first side if there is one. Appendix~\ref{closures} gives a nonzero
contraction for every one of these patterns. Bilinearity in the fans
then gives a nonzero contraction before compression, since a sum
equal to one has a nonzero summand. Reverse the cubic reductions.
\end{proof}

Together with the ordinary lower bounds, Proposition~\ref{large},
Theorem~\ref{klee}, Proposition~\ref{k4} and Theorems~\ref{one}
and~\ref{pruning} prove Theorem~\ref{lists}.

\subsection{The remaining list question}
Do five-element lists suffice for all Halin graphs of maximum degree
four~\cite[Problem 2]{BBS}? Survival alone cannot decide this.
With $h$ hubs and $b$ cubic internal vertices the degree sum gives
$2h+b+2$ leaves and $5h+3b+3$ graph edges. The excess of the total
exponent capacity over the degree is
\[
 8|E(G)|-\deg P_G
 =7|E(G)|-18h-9(2h+2b+2)=3+3b-h.
\]
For $h>3+3b$ the truncated polynomial vanishes over every field.
Already four internal vertices on a path, with leaves added to give
each degree four, defeat this test. Section~\ref{palette} still colors
that graph from any common palette of five colors.

\pdfbookmark[1]{References}{bibliography}

\appendix
\makeatletter
\let\ordinarysectionformat\@seccntformat
\renewcommand{\@seccntformat}[1]{Appendix~\thesection.\quad}
\makeatother
\section{Finite identities for the pruning argument}\label{certificates}
\makeatletter
\let\@seccntformat\ordinarysectionformat
\makeatother

We specify the three calculations in Section~\ref{many}. Each asks
for membership in a span or for one nonzero entry. The ranges below
give finite tests independent of the graph. The file
\code{branches.json} lists the summands and successful entries
so that no search is needed to verify them. All arithmetic here is
over $\F$.

Order the open ports as stem, left rim, right rim, always with outgoing
exponent first. Code $5p+q$ requests exponents $(p,q)$ in the
indicated direction and its reverse, with $0\le p,q\le4$. Thus code
$19$ means $(3,4)$ and code $23$ means $(4,3)$. A word of codes has
\emph{deficit} $\sum(8-p-q)$. The set $\I$ of five-code words of
deficit at most one consists of the all-$24$ word and ten words with
one entry $19$ or $23$.

For any join, sum the product of the input tensor entries and a factor
\eqref{edge} per joining edge over all joined port states. The free
states index the result. Equivalently, replace the index at the tail
of a joining edge by a matrix product with $E_{pq}$, then identify
it with the index at the head and sum. A cubic port has $15$ states
and a hub port has $20$. Indeed the incoming variable occurs in only
$d-1$ factors at its endpoint. All shifts below affect only outgoing
variables.
\begin{itemize}
\item $P_t(A,B,C)$ joins a hub to three sectors from left to right.
Its five codes specify, in order, hub to $A$, $A$ to $B$, hub to
$B$, $B$ to $C$, hub to $C$. Join adjacent sectors from the right
port of one to the left port of the next. The free ports are the hub
stem and the two outer rim ports.
\item $D^0_a(X,Y)$ adds a cubic parent above $X$ with side branch
$Y$ on the left. Its three codes specify parent to $Y$, $Y$ to $X$
and $X$ to parent. The middle edge goes from the right port of $Y$
to the left port of $X$. For a right step $D^1_a$ swap the rim
indices of $X$ before applying $D^0_a$ and swap those of the answer
afterwards. The numbering of the ports of $Y$ is local to the step.
\end{itemize}

\subsection{Compressing the fan}\label{fans}
Use bits of weight $1,2,4$ for expanded sectors from left to right.
When an outside sector is expanded, reflection leaves masks
$b=1,3,5,7$. For each such mask and each $t\in\I$, the span of fan
extractions contains $P_t(F,F,F)$. To check this, in the record
\code{base}$b$ form each tensor in the array \code{atoms} as follows.
An entry supplies a word $u$ of five codes and one triple $r$ per
marked sector in order. Use $\T_r(F,F,F)$ in each such sector and
$F$ elsewhere, then apply $P_u$. Here the three codes of $r$ may
have any deficit. For each $t$, add the tensors at the zero-based
indices in \code{images} for $t$. Entrywise comparison with
$P_t(F,F,F)$ gives the following counts.
\[
\begin{array}{lrrrr}
 \toprule
 b&1&3&5&7\\
 \midrule
 \text{tensors used}&278&348&550&538\\
 \text{terms in the eleven sums}&663&786&1202&1173\\
 \text{nonzero differences}&0&0&0&0\\
 \bottomrule
\end{array}
\]
One can instead enumerate the columns in this span test. For a target
of deficit $e$ and $k$ expanded sectors retain exactly those for
which the deficits of $u$ and the $k$ triples sum to $3k+e$, by
homogeneity. Apply the pivot procedure of Lemma~\ref{triangles}.
Reflection permutes $\I$ because reversing either rim edge exchanges
the two exponents.

Consequently the two remaining fan types $c=0,1$ can use the inputs
$P_t(F,C_j,F)$, $t\in\I$, with $j=-1$ for $c=0$ and $0\le j<56$
for $c=1$. In the latter case only the middle sector is expanded.

\subsection{Two steps above a fan}\label{steps}
By reflection the first side is on the left. Write $d=0,2$ for the
second side on the left or right respectively. The bits of
$l=0,1,2,3$ mark the expanded sides, low bit first.
Use the four digits $2,d,l,c$ in order as the key.
For each row $(t,j,(a,i),(b,k),w_1,\ldots,w_s)$ perform
\[
 \begin{aligned}
 X&\gets P_t(F,C_j,F),\\
 X&\gets D^0_a(X,C_i),\\
 X&\gets D^{d/2}_b(X,C_k),\\
 X&\gets X\prod_{\nu=1}^{s}x_{w_\nu/2}.
 \end{aligned}
\]
Here $x_0,x_1,x_2$ are the outgoing variables in port order,
$w_\nu\in\{0,2,4\}$ and fifth powers are discarded.
Side indices are $-1$ for bare sectors and $0,\ldots,55$ for
expanded ones. Summing the final arrays for each key gives $F$.
Their lengths are given below.
\[
\begin{array}{ccrrrr}
 \toprule
 d&c& l=0&l=1&l=2&l=3\\
 \midrule
 0&0&221&221&234&224\\
 0&1&235&230&238&240\\
 2&0&239&229&209&236\\
 2&1&250&248&228&230\\
 \bottomrule
\end{array}
\]
For a span test use all such sectors, $t\in\I$, step words of
deficit at most four each and $s\le2$. The three deficits plus $s$
must sum to five.

\subsection{Closing a path}\label{closures}
For $0\le m\le4$, use $m$ bits of $d$ for right steps, fixing
the low bit to zero if $m>0$. The $m+2$ bits of $l$ give the two fan
types with the $m$ side indicators between them, low bit first.
At the decimal key \(d\text{-}l\) in \code{end}$m$ read
\[
       (t,i,u,j,(a_1,k_1),\ldots,(a_m,k_m),r).
\]
Form $X=P_t(F,C_i,F)$ and $R=P_u(F,C_j,F)$ with $t,u\in\I$.
Replace $X$ successively by $D^{d_f}_{a_f}(X,C_{k_f})$, where
$d_f$ is bit $f-1$ of $d$. Join $R$ to $X$ by three edges in
the port order of $R$, directed from $R$ to $X$, using the triple
$r$. Match stems and interchange left and right. The result is one
for every key. The deficit summed over $t,u,a_1,\ldots,a_m,r$ is
$1+3m$, which also bounds an exhaustive search for the indicated
entry. For adjacent hubs with bare sectors, for example, take
$t=(24,24,24,24,19)$ and all other codes $24$.
\[
\begin{array}{lrrrrr}
 \toprule
 m&0&1&2&3&4\\
 \midrule
 \text{directions up to reflection}&1&1&2&4&8\\
 \text{patterns per direction}&4&8&16&32&64\\
 \text{odd contractions}&4&8&32&128&512\\
 \bottomrule
\end{array}
\]

The programs \code{check.py} and \code{independent.py} in \code{anc}
verify the $44$ fan identities, $16$ ideal identities and $684$
closures. The second uses a determinant, reordered states and named
ports. See \code{README.tex} for the remaining checks.
\end{document}